\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\usepackage{tikz-cd}
\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\DeclareMathOperator{\Pl}{Pl}
\title[Open embeddings of the plane and exact $2$-forms]{Open Embeddings of the Affine Plane into Affine Surfaces with an Exact $2$-Form}
\author{Ryosuke Adachi}
\date{December 24, 2026}
\begin{document}
\begin{abstract}
Let $S$ be a smooth complex affine surface with an exact nowhere vanishing $2$-form and an
$\mathbb A^1$-fibration $\rho\colon S\to\mathbb A^1$.
It is known that the union of one component of multiplicity $1$ from each fiber of $\rho$ is an open plane
of $S$, that is, an open subset isomorphic to the affine plane.
We show that every open plane arises in this way, so there are only finitely many.
The Danielewski surface $x^my=f(z)$, where $f$ has $d\ge2$ roots, all simple, has exactly $d$ open planes
if $m\ge2$.
If $m=1$, it has infinitely many, but no exact nowhere vanishing $2$-form.
As an application, we describe the Galois \'etale morphisms of degree at least $2$ from the plane to
surfaces with an exact nowhere vanishing $2$-form, without assuming a fibration.
The plane then lies in a cyclic \'etale covering of an open subset of the surface, as the union of one
component from each fiber of an $\mathbb A^1$-fibration.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Many smooth affine surfaces contain the affine plane $\A^2$ as an open subset.
A standard construction starts from a smooth affine surface $S$ and an \emph{$\A^1$-fibration}
$\rho\colon S\to\A^1$, that is, a surjective morphism whose general fiber is isomorphic to $\A^1$.
Removing all components but one from every fiber of $\rho$ gives an open subset isomorphic to $\A^2$,
provided that the kept components have multiplicity $1$ (\cref{lem:planes-if}, after \cite[Lemma~3.1(a)]{Fib}).
Arzhantsev gives the same construction for the case where all fibers of $\rho$ are reduced
\cite[Remark~3]{Arz}.
For the Danielewski surfaces $x^my=f(z)$ in $\A^3$, where $m\ge1$ and $f$ is a polynomial with simple roots,
this gives open subsets isomorphic to $\A^2$ that appear in \cite[Example~3.1]{DP09} and, for $m\ge2$, in
\cite[Lemma~4.1]{EtDan}.

Borisov, Gabber and Vasiu ask to classify the open embeddings of $\A^n$ into the hypersurfaces
$g+hx_{n+1}=0$ of $\A^{n+1}$, where $g$ and $h$ are coprime polynomials in the coordinates $x_1,\dots,x_n$ of $\A^n$
\cite[Section~2]{BGV}.
For $n=2$, these hypersurfaces include the Danielewski surfaces $x^my=f(z)$.
They also ask to identify more smooth affine surfaces with a proper open subset isomorphic to $\A^2$
\cite[Appendix~C, Problem~P14]{BGV}.

\subsection{Results}\label{subsec:results}
We first determine the open planes of a surface with an exact $2$-form and an $\A^1$-fibration onto $\A^1$.
An \emph{open plane} of a surface $S$ is an open subset isomorphic to $\A^2$, and $\Pl(S)$ denotes the set of
open planes of $S$.
A regular $2$-form $\omega$ is \emph{exact} if $\omega=d\theta$ for a regular $1$-form $\theta$.
A \emph{variable} is one of two polynomials that generate $\C[\A^2]$.

\begin{theorem}\label{thm:planes}
Let $S$ be a smooth affine surface with an exact nowhere vanishing regular $2$-form, and let
$\rho\colon S\to\A^1$ be an $\A^1$-fibration.
\begin{enumerate}
\item An open subset $U\subseteq S$ is an open plane if and only if $U$ is the union of one component of
multiplicity $1$ from each fiber of $\rho$.
\item For every $U\in\Pl(S)$, the restriction $\rho|_U$ is a variable.
\item Let $r_c(\rho)$ be the number of components of multiplicity $1$ of the fiber of $\rho$ over
$c\in\A^1$.
Then $r_c(\rho)=1$ for all but finitely many $c$, and $\lvert\Pl(S)\rvert=\prod_{c\in\A^1}r_c(\rho)$.
In particular, $\Pl(S)$ is finite.
\end{enumerate}
\end{theorem}

The direction ``if'' in (a) is the construction above.
The direction ``only if'' rests on \cref{prop:variable}: under the hypotheses of \cref{thm:planes}, the
function $\rho$ is constant on every component of the complement of an open plane $A$, and $\rho|_A$ is a
variable.
Its proof uses exactness, through the residue of a $1$-form, to exclude a reducible fiber (\cref{sec:prelim}).
By (a), such a surface has a proper open plane if and only if every fiber of $\rho$ has a component of
multiplicity $1$ and some fiber is reducible.
Within this class, this identifies the surfaces asked for in \cite[Appendix~C, Problem~P14]{BGV}; we do not
treat the embedding dimensions and the complete intersection property that the problem also asks for.
Without a fibration onto $\A^1$, we do not know whether $\Pl(S)$ is finite (\cref{q:no-fibration}).

We now determine $\Pl(S)$ for the Danielewski surfaces $x^my=f(z)$.

\begin{theorem}\label{thm:xmy}
Let $m\ge1$, let $f\in\C[z]$ have the roots $a_1,\dots,a_d$ with $d\ge2$, all simple, and let
$S\subset\A^3$ be the Danielewski surface $x^my=f(z)$.
For $1\le l\le d$, let $L_l$ be the line $\{x=0,\ z=a_l\}$.
\begin{enumerate}
\item If $m\ge2$, then $\Pl(S)$ consists of the $d$ open sets $U_i=S\setminus\bigcup_{l\ne i}L_l$ with
$1\le i\le d$.
\item If $m=1$, then $\Pl(S)$ is infinite.
\end{enumerate}
\end{theorem}

For $m\ge2$, the surface $S$ carries an exact form, and \cref{thm:planes} applies to the fibration $x$.
For $m=1$, automorphisms of $S$ move $U_1$ to infinitely many other open planes, whose complements
are not unions of components of fibers of $x$ (\cref{sec:examples}).
Moreover, $S$ carries a nowhere vanishing regular $2$-form but no exact one (\cref{lem:xmy-nonexact}).
So exactness in \cref{thm:planes} cannot be weakened to the triviality of the canonical bundle.

Two open embeddings of $\A^2$ into $S$ with the same image differ by an automorphism of $\A^2$.
Hence, for $m\ge2$, \cref{thm:xmy}(a) classifies the open embeddings $\A^2\to S$ up to automorphisms of
$\A^2$, as asked in \cite[Section~2]{BGV} for these surfaces: there are exactly $d$ classes.
Up to automorphisms of $S$ as well, they correspond to the orbits of the automorphism group of $S$ on
$\{U_1,\dots,U_d\}$.

As an application, we describe the Galois \'etale morphisms of degree at least $2$ from the plane to a
surface with an exact $2$-form.
The \emph{degree} of an \'etale morphism $\varphi\colon\A^2\to S$ is the degree of the extension
$\C(\A^2)/\C(S)$, and $\varphi$ is \emph{Galois} if this extension is Galois.
A \emph{cyclic \'etale covering} of degree $n$ is a finite \'etale morphism of degree $n$ whose extension of
function fields is Galois with a cyclic group.
The image of $\varphi$ is open, so $S\setminus\varphi(\A^2)$ has finitely many irreducible components.
We write $S_\varphi$ for the complement in $S$ of those of dimension $1$.
Thus $\varphi(\A^2)\subseteq S_\varphi$, and $S_\varphi\setminus\varphi(\A^2)$ is finite.

\begin{theorem}\label{thm:galois}
Let $S$ be a smooth affine surface with an exact nowhere vanishing regular $2$-form, and let
$\varphi\colon\A^2\to S$ be a Galois \'etale morphism of degree $n\ge2$.
\begin{enumerate}
\item There is an $\A^1$-fibration $\rho\colon S_\varphi\to\A^1$ whose fiber over $0$ is $n\Gamma$ for a
curve $\Gamma\cong\A^1$ and whose other fibers are reduced and have at most $n$ components.
\item For every $\rho$ as in \textup{(a)}, let $t$ be a root of $T^n-\rho$ in an extension of $\C(S)$, and let
$\widetilde S$ be the normalization of $S_\varphi$ in $\C(S)(t)$.
The projection $\nu\colon\widetilde S\to S_\varphi$ is a cyclic \'etale covering of degree $n$, and
$\varphi=\nu\circ\iota$ for an open embedding $\iota\colon\A^2\to\widetilde S$.
\item The image of $\iota$ is the union of one component of every fiber of the function
$t\colon\widetilde S\to\A^1$.
Moreover, the image of $\varphi$ is $S_\varphi$.
\end{enumerate}
\end{theorem}

The objects of \cref{thm:galois} form the commutative diagram
\[
\begin{tikzcd}
\A^2 \arrow[r, "\iota"] & \widetilde S \arrow[r, "\nu"] \arrow[d, "t"'] & S_\varphi \arrow[d, "\rho"]
\arrow[r, phantom, "\subseteq"] & S \\
& \A^1 \arrow[r, "\tau\mapsto\tau^n"'] & \A^1 &
\end{tikzcd}
\]
in which $\varphi$ is the composition of the top row.

The surface $S_\varphi$ has an $\A^1$-fibration onto a smooth curve, because its logarithmic Kodaira dimension
is $-\infty$.
The proof lifts this fibration to the normalization of $S_\varphi$ in $\C(\A^2)$, which is a finite \'etale
covering that contains the plane \cite[Lemma~1.2\,(2)]{M05}.
It shows that the base of the lift is $\A^1$, with the Galois group acting by roots of unity, and then
applies \cref{thm:planes} to $\widetilde S$ and $t$.
Conversely, every $\A^1$-fibration with the fibers in (a) gives Galois \'etale morphisms of degree $n$ from
the plane, and for this no $2$-form is needed (\cref{thm:converse}).
This is essentially a construction of Miyanishi \cite[Lemma~1.13]{M05}.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Open planes.}
Borisov, Gabber and Vasiu show that the complement of an open plane in a connected normal affine surface is a
disjoint union of curves isomorphic to $\A^1$ \cite[Corollary~11.4(1)]{BGV}.
Every variable of the plane extends to a morphism from the surface to $\PP^1$ that is constant on each of
these curves \cite[Lemma~11.1]{BGV}.
These results start from the variables of the plane, whereas \cref{prop:variable} starts from a function on
the surface.
To our knowledge, \cref{prop:variable} and the direction ``only if'' of \cref{thm:planes}(a), and hence (b)
and (c), are new.
Given (a), part (b) also follows from results of Miyanishi and Sugie \cite[Lemma~1.7]{MS80} and of Neumann
and Norbury \cite[Theorem~2]{NN02}.

\emph{Danielewski surfaces.}
The $d$ open planes $U_i$ of \cref{thm:xmy}(a) are known, but we have not found the equality in
\cref{thm:xmy}(a).
For $f=1-z^d$, the surface $x^my=f(z)$ is the universal covering of an affine pseudo-plane.
Masuda and Miyanishi give its $d$ open planes $U_i$ as bundle charts and show that $x$ is its only
$\A^1$-fibration for $m\ge2$ \cite[Lemma~2.6]{MM05}.
Borisov, Gabber and Vasiu also construct two open embeddings of the plane into $xy=f(z)$ that do not differ
by automorphisms of the plane and of the surface, when $f$ has at least three roots and all are simple
\cite[Propositions~13.1 and~13.3]{BGV}.
\Cref{thm:xmy}(b) follows from the known automorphisms of $xy=f(z)$, but we have not found it stated.

\emph{\'Etale morphisms from the plane.}
For $S=\A^2$, an \'etale morphism of degree at least $2$ would contradict the plane Jacobian conjecture,
which is open \cite{BCW}.
A Galois one does not exist, by a theorem of Campbell \cite[Theorem, p.~244]{Cam73}.
So \cref{thm:galois} concerns surfaces other than $\A^2$, and it says nothing about the conjecture.
Surjective \'etale morphisms from the plane onto the Danielewski surfaces $x^my=f(z)$ with $m\ge2$ are
constructed in \cite{EtDan}.
They are not Galois \cite[Proposition~6.4]{EtDan}.

\emph{Galois \'etale morphisms.}
Miyanishi studied Galois \'etale morphisms from the plane whose image has a finite complement \cite{M05}.
Consider the curves outside the plane in the normalization of $S$ in $\C(\A^2)$.
Under the condition, called (H), that any two images of these curves under the Galois group are equal or
disjoint, he showed that these curves are components of fibers of an $\A^1$-fibration
\cite[Lemma~1.12]{M05}.
\Cref{thm:galois} allows curves in the complement of the image.
Its hypothesis, the existence of an exact form on $S$, implies the condition (H) (\cref{rem:H}).
To our knowledge, part (c) of \cref{thm:galois} is new, both because (H) is not assumed and because the
complement of the image may contain curves.

\subsection{Notation}\label{subsec:notation}
All varieties are defined over $\C$.
Points are closed points.
A surface is irreducible, and a curve on a surface is a closed subset of pure dimension $1$.
In \cref{thm:galois} and \cref{sec:galois}, the letter $\rho$ denotes a fibration of $S_\varphi$, or of the
surface $S'$ of \cref{thm:converse}.
A tilde denotes an object on a covering.

\subsection{AI disclosure}
The results and proofs were obtained primarily with the help of Claude Fable 5.2 and
Claude Opus 5.6, and the text was written with Claude Opus 5.5.
\section{Open planes and \texorpdfstring{$\A^1$}{A1}-fibrations}\label{sec:prelim}
This section proves \cref{thm:planes}.
The main step is \cref{prop:variable}: for an open plane $A$ of $S$, the function $\rho$ is constant on every
component of $S\setminus A$, and $\rho|_A$ is a variable.
To prove it, we remove from $S$ the components of $S\setminus A$ on which $\rho$ is constant and show that
the remaining surface is $A$.
A completion of $A$ shows that the fibers of $\rho$ on this surface are reduced and that at most one of them
is reducible (\cref{prop:plane-function-nonexact}).
Exactness excludes the reducible fiber, through the residue of a $1$-form (\cref{lem:separate}) and the
divisor class group (\cref{lem:class-group}).
In \cite{Fib}, results on $\A^1$-fibrations of smooth affine surfaces with trivial canonical bundle are
applied to the sources of \'etale morphisms to the plane; here we apply them to surfaces that contain the
plane.

\subsection{Fibrations and open planes}\label{subsec:facts}
We collect the facts on $\A^1$-fibrations and open planes that the later sections use, and prove the
direction ``if'' of \cref{thm:planes}(a), which needs no $2$-form.

An \emph{$\A^1$-fibration} of a smooth surface is a surjective morphism onto a smooth curve whose general
fiber is isomorphic to $\A^1$.
Let $\rho\colon S\to C$ be an $\A^1$-fibration on a smooth affine surface.
For a point $c$ of $C$, we write $\rho^*(c)=\sum_j\mu_j\Gamma_j$ for the fiber of $\rho$ over $c$ as a
divisor, with distinct components $\Gamma_j$ and multiplicities $\mu_j$.
The fiber is \emph{reduced} if all $\mu_j$ equal $1$.
We regard the function field $\C(C)$ of $C$ as a subfield of $\C(S)$ by $\rho$.

\begin{lemma}\label{lem:fibers-A1}
Let $\rho\colon S\to C$ be an $\A^1$-fibration on a smooth affine surface.
\begin{enumerate}
\item The components of every fiber of $\rho$ are pairwise disjoint curves isomorphic to $\A^1$.
\item There is a nonempty open subset $C_0$ of $C$ such that $\rho^{-1}(C_0)$ is isomorphic to
$C_0\times\A^1$ over $C_0$.
In particular, all but finitely many fibers of $\rho$ are reduced and irreducible, and the generic fiber
of $\rho$ is the affine line over $\C(C)$.
\end{enumerate}
\end{lemma}
Part (a) and the first sentence of (b) are \cite[Lemma~2.2]{Fib}.
The second sentence of (b) follows from the first, because $C\setminus C_0$ is finite.
By (b), the coordinate ring of the generic fiber of $\rho$ is $\C(C)[v]$ for an element $v$ of $\C(S)$.
We call $v$ a \emph{coordinate of the generic fiber}.

\begin{lemma}\label{lem:zmt}
A quasi-finite, separated and birational morphism from a variety to a normal variety is an open
embedding.
\end{lemma}
\begin{proof}
By Zariski's main theorem \cite[Th\'eor\`eme~8.12.6]{EGA4}, the morphism factors as an open embedding
followed by a finite morphism.
After its source is replaced by the closure of the image of the open embedding, the finite morphism is
birational, hence an isomorphism because the target is normal.
\end{proof}

\begin{lemma}\label{lem:open-plane}
Let $A$ be an open plane of a smooth affine surface $S$.
Then $S\setminus A$ is a disjoint union of finitely many curves isomorphic to $\A^1$.
\end{lemma}
This is \cite[Corollary~11.4(1)]{BGV}, which shows that every connected component of $S\setminus A$ is
irreducible and isomorphic to $\A^1$.

\begin{lemma}\label{lem:class-group}
Let $A$ be an open plane of a smooth affine surface $S$.
\begin{enumerate}
\item Every unit of $\mathcal O(S)$ is constant.
\item The divisor class group of $S$ is free, and the classes of the components of $S\setminus A$
form a basis.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A unit of $\mathcal O(S)$ restricts to a unit of $\mathcal O(A)\cong\C[\A^2]$, which is constant, so the
unit is constant.

(b) The classes of the components of $S\setminus A$ generate the class group of $S$, because the
class group of $A\cong\A^2$ is zero.
A relation between them is the divisor of a rational function on $S$ whose restriction to $A$ is a
unit of $\mathcal O(A)$, hence constant, so the relation is trivial.
\end{proof}
Every smooth affine surface with an \'etale morphism to $\A^2$ carries an exact nowhere vanishing $2$-form,
namely the pull-back of $da\wedge db=d(a\,db)$ for the coordinates $a$, $b$ of $\A^2$.
If $S$ has an open plane, then its nowhere vanishing $2$-forms are constant multiples of each other by
\cref{lem:class-group}(a), so exactness is a property of $S$.

\begin{lemma}\label{lem:planes-if}
Let $\rho\colon S\to\A^1$ be an $\A^1$-fibration on a smooth affine surface, and let $U$ be the union of one component of multiplicity $1$ of $\rho^*(c)$ for
every $c\in\A^1$.
Then $U$ is an open plane of $S$, and $\rho|_U$ is a variable.
\end{lemma}
\begin{proof}
The components that are not chosen lie in finitely many fibers by \cref{lem:fibers-A1}(b), so $U$ is open.
It is affine by \cite[Lemma~2.1]{Fib}, so $\rho|_U$ is affine.
The morphism $\rho|_U$ is flat, because $U$ is integral and dominates the smooth curve $\A^1$, and it is
surjective.
Its generic fiber is the affine line over $\C(\rho)$ by \cref{lem:fibers-A1}(b), and each of its fibers is a
chosen component of multiplicity $1$, which is reduced and isomorphic to $\A^1$ by
\cref{lem:fibers-A1}(a).
So $\rho|_U$ is a Zariski locally trivial $\A^1$-bundle by a theorem of Kambayashi and Miyanishi
\cite[Theorem~1]{KM78}.
It is trivial, because $\operatorname{Pic}(\A^1)=0$ and $H^1(\A^1,\mathcal O)=0$, as in the proof of
\cite[Lemma~3.1(a)]{Fib}.
So there is an isomorphism $U\to\A^1\times\A^1$ whose first component is $\rho|_U$, and $\rho|_U$ is a
variable.
\end{proof}

\subsection{The boundary of an open plane}\label{subsec:boundary}
Without assuming exactness, we restrict the reducible and non-reduced fibers of $\rho$ by means of a
completion of an open plane.

\begin{proposition}\label{prop:plane-function-nonexact}
Let $S$ be a smooth affine surface with a nowhere vanishing regular $2$-form, let $A$ be an open plane
of $S$, and let $\rho\colon S\to\A^1$ be an $\A^1$-fibration that is constant on no component of
$S\setminus A$.
Then all fibers of $\rho$ are reduced, and at most one of them is reducible.
\end{proposition}

\begin{lemma}\label{lem:completion}
In the situation of \cref{prop:plane-function-nonexact}, there are a smooth projective surface $V$
containing $A$ as an open subset and a morphism $\bar\rho\colon V\to\PP^1$ extending $\rho|_A$ with the
following properties.
\begin{enumerate}
\item The surface $V$ is obtained from $\PP^2$, which contains $A$ as the complement of a line, by
finitely many blow-ups. The center of each blow-up is a point at which the rational map to $\PP^1$
defined by $\rho|_A$ is not defined.
\item The set $D=V\setminus A$ is a divisor with simple normal crossings, its components are smooth
rational curves, and its dual graph is a tree.
\item The morphism $\bar\rho$ is a $\PP^1$-fibration.
\item The fiber $D_\infty=\bar\rho^{-1}(\infty)$ is contained in $D$ and is connected.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Embed $A$ in $\PP^2$ as the complement of a line.
Blow up, one at a time, points at which the rational map $\PP^2\dashrightarrow\PP^1$ defined by $\rho|_A$
is not defined, until it is a morphism.
Each blow-up lowers the self-intersection number of a general member of the pencil defined by
$\rho|_A$, and this number is nonnegative.
So the process ends with a smooth projective surface $V$ and a morphism $\bar\rho\colon V\to\PP^1$
that extends $\rho|_A$.

(b) All blown-up points lie outside $A$.
So $D$ is the inverse image of a line in $\PP^2$ under blow-ups with centers on the successive
inverse images of this line, which gives the three properties.
For the tree, see also \cite[Theorem~1.4(a)]{Le08}.

(c) A \emph{$\PP^1$-fibration} is a surjective morphism from a smooth projective surface onto a smooth
projective curve whose general fiber is isomorphic to $\PP^1$.
By \cref{lem:fibers-A1}(b), the generic fiber of $\rho$ is the affine line over $\C(\rho)$.
The generic fiber of $\bar\rho$ is a smooth projective curve with the same function field, so it is
the projective line over $\C(\rho)$.
Hence $\bar\rho$ is a $\PP^1$-fibration.

(d) Since $\rho|_A$ is regular, the fiber $D_\infty$ is contained in $D$.
It is connected, because a singular fiber of a $\PP^1$-fibration is connected \cite[Lemma~1.4.2(1)]{GMM},
and the other fibers are isomorphic to $\PP^1$.
\end{proof}

We call a component of $D$ \emph{polar} if $\bar\rho=\infty$ on it, \emph{horizontal} if $\bar\rho$ is
not constant on it, and \emph{vertical} if $\bar\rho$ is constant and finite on it.
So $D_\infty$ is the union of the polar components.

\begin{lemma}\label{lem:chains}
In the situation of \cref{lem:completion}, remove the polar components from the dual graph of $D$.
Then every connected component of the remaining graph is a chain.
One end of the chain is a horizontal component, and it is the only component in the chain that meets
$D_\infty$.
All other components in the chain are vertical, and their self-intersection numbers are at most
$-2$.
\end{lemma}
Apart from the bound on the self-intersection numbers, the statement is close to
\cite[Theorem~1.4(b)]{Le08}, which concerns a minimal sequence of blow-ups
\cite[Definition~1.3]{Le08}.
\begin{proof}
We regard $\rho$ as a rational function on each surface between $\PP^2$ and $V$.
We call the complement of $A$ in such a surface its boundary, and we call a component of the boundary
polar if $\rho$ has a pole along it.
Every blown-up point lies on a polar component.
Indeed, the intermediate surfaces are normal, and $\rho$ has poles only along polar components.
So $\rho$ is regular at every point outside the polar components, whereas it is not regular at a
blown-up point by \cref{lem:completion}(a).

The line $\PP^2\setminus A$ is polar, because $\rho|_A$ is a nonconstant polynomial.
So every component $B$ of $D$ that is not polar is created by a blow-up.
When $B$ is created, it meets at most two other components of the boundary.
Later blow-ups at points of $B$ have their centers at intersections of $B$ with polar components.
Each of these blow-ups replaces one neighbor of $B$ by another.
Hence $B$ has at most two neighbors in the dual graph of $D$.

This graph is a tree, and its polar vertices form a nonempty connected subgraph.
So every connected component of the remaining graph is joined to this subgraph by exactly one
edge.
Its vertices have at most two neighbors in $D$, so it is a chain with an end on this edge.
On this end, $\bar\rho$ takes the value $\infty$ but is not identically $\infty$, so the end is
horizontal.
The other components in the chain are disjoint from $D_\infty=\bar\rho^{-1}(\infty)$.
Being complete curves, they are vertical.

Let $B$ be a vertical component, created by the blow-up of a point $P$.
Its self-intersection number is $-1$ when it is created.
Suppose that no later center lies on $B$.
Then a neighborhood of $B$ in $V$ is the blow-up of a neighborhood of $P$.
Since $\bar\rho$ is constant and finite on $B$, the function $\rho$ is regular near $B$.
So $\rho$ is regular on a punctured neighborhood of $P$, and at $P$ by normality.
But the map defined by $\rho$ was not defined at $P$, a contradiction.
Hence a later center lies on $B$, and the self-intersection number of $B$ in $V$ is at most $-2$.
\end{proof}

\begin{lemma}\label{lem:orders}
In the situation of \cref{lem:completion}, let $\omega$ be a nowhere vanishing regular $2$-form on
$S$, regarded as a rational $2$-form on $V$.
The components of $D$ that are not polar have the following properties.
\begin{enumerate}
\item For every component $H$ of $S\setminus A$, there is a horizontal component $\bar H$ of $D$
with the same local ring in $\C(S)$, and $\omega$ has order $0$ along $\bar H$. There is exactly
one other horizontal component $E$. The restriction $\bar\rho|_E\colon E\to\PP^1$ is an isomorphism,
and $\omega$ has order $-2$ along $E$.
\item The order of $\omega$ along every vertical component is at most $0$.
\item The chain of \cref{lem:chains} that contains $E$ has at most one vertical component.
If this component exists, then $\omega$ has order $-1$ along it.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is a computation on the generic fiber, and the other parts follow from the adjunction
formula along a chain.

(a) Let $A_\eta$, $S_\eta$ and $V_\eta$ be the generic fibers of $\rho|_A$, $\rho$ and $\bar\rho$,
respectively.
By \cite[Lemma~3.1(c)]{Fib}, $S_\eta$ is the spectrum of $\C(\rho)[v]$ for a coordinate $v$ of the generic
fiber with $\omega=d\rho\wedge dv$.
By \cref{lem:completion}(c), $V_\eta$ is the projective line over $\C(\rho)$, and it has the function
field of $S_\eta$.
So the identity of the open subset $A_\eta$ of $S_\eta$ extends to an open embedding $S_\eta\to V_\eta$,
whose complement is the rational point $v=\infty$.
The closed points of $V_\eta\setminus A_\eta$ are the generic points of the horizontal components
of $D$.
Those in the image of $S_\eta\setminus A_\eta$ are the generic points of the components of
$S\setminus A$, because $\rho$ is constant on none of them.
This gives the components $\bar H$.
The form $\omega$ has order $0$ along $\bar H$, because this order depends only on the local ring
and $\omega$ has neither zeros nor poles on $S$.

The point $v=\infty$ gives $E$.
So $\bar\rho|_E$ is a birational morphism of smooth projective curves, that is, an isomorphism.
With $v'=1/v$, we get $\omega=-v'^{-2}d\rho\wedge dv'$.
Since $v'$ is a local equation of $E$ at its generic point, the order of $\omega$ along $E$ is
$-2$.

(b), (c) Consider a chain of \cref{lem:chains} with horizontal component $D_0$ and vertical
components $D_1,\dots,D_k$ in this order, where $k\ge1$.
Let $\beta_i-1$ be the order of $\omega$ along $D_i$ for $0\le i\le k$, and put $\beta_{k+1}=1$.
Let $\alpha_i=-D_i^2$, so $\alpha_i\ge2$ for $1\le i\le k$.
The divisor $K_V$ of $\omega$ is a canonical divisor of $V$ supported on $D$.
For $1\le i\le k$, the adjunction formula \cite[Chapter~V, Proposition~1.5]{Hartshorne} for the smooth
rational curve $D_i$ gives $K_V\cdot D_i=\alpha_i-2$.
The only components of $D$ that meet $D_i$ are its neighbors in the chain.
Hence $(\beta_{i-1}-1)+(\beta_{i+1}-1)-\alpha_i(\beta_i-1)=\alpha_i-2$, that is,
\begin{equation}\label{eq:chain}
\alpha_i\beta_i=\beta_{i-1}+\beta_{i+1}\qquad(1\le i\le k).
\end{equation}
By (a), $\beta_0$ is $-1$ if $D_0=E$, and $1$ otherwise.
Let $M$ be the maximum of $|\beta_0|,\dots,|\beta_{k+1}|$.

Suppose that $|\beta_i|=M$ for some $i$ with $1\le i\le k$.
Since $\alpha_i\ge2$, \eqref{eq:chain} gives $\beta_{i-1}=\beta_{i+1}=\beta_i$.
By induction, all $\beta_i$ are equal to $\beta_{k+1}=1$.
In particular, $D_0\ne E$, and $\omega$ has order $0$ along $D_1,\dots,D_k$.

Otherwise, $M=1$ is attained only at the ends, and $\beta_i=0$ for $1\le i\le k$.
So $\omega$ has order $-1$ along $D_1,\dots,D_k$.
This proves (b).
If $D_0=E$, then $\beta_i=0$ for $1\le i\le k$, and \eqref{eq:chain} for $i=1$ gives
$\beta_2=-\beta_0=1$.
Hence $k=1$, which proves (c).
\end{proof}

\begin{lemma}\label{lem:embedding}
In the situation of \cref{lem:completion}, the identity of $A$ extends to an open embedding
$\kappa\colon S\to V$.
Its image is the union of $A$ and the curves $\bar H\setminus D_\infty$, where $H$ runs through the
components of $S\setminus A$ and $\bar H$ is as in \cref{lem:orders}(a).
No vertical component of $D$ meets one of the curves $\bar H$, and every component of $S\setminus A$ is
finite over $\A^1$.
\end{lemma}
\begin{proof}
Let $\omega$ be a nowhere vanishing regular $2$-form on $S$.
The idea is that a curve contracted by the projection $\operatorname{pr}_1$ to $S$ defined below would give
a zero of $\omega$ on $\bar\rho^{-1}(\A^1)$, where there is none.
Let $W$ be the normalization of the closure in $S\times V$ of the diagonal of $A$, and let
$\operatorname{pr}_1\colon W\to S$ and $\operatorname{pr}_2\colon W\to V$ be the projections.
Both are birational, $\operatorname{pr}_1$ is proper, and
$\rho\circ\operatorname{pr}_1=\bar\rho\circ\operatorname{pr}_2$.

Suppose that $\operatorname{pr}_1$ contracts a curve $\Sigma\subset W$ to a point.
The surface $W$ is smooth at a general point of $\Sigma$, and the differential of
$\operatorname{pr}_1$ has rank at most $1$ there.
So $\omega$ has positive order along $\Sigma$.
Since $W$ is finite over its image in $S\times V$, the morphism $\operatorname{pr}_2$ does not contract
$\Sigma$.
Let $\Sigma'$ be the closure of $\operatorname{pr}_2(\Sigma)$.
The local ring of $W$ at $\Sigma$ dominates the local ring of $V$ at $\Sigma'$.
Both are discrete valuation rings of the field $\C(S)$, so they are equal, and $\omega$ has
positive order along $\Sigma'$.
But $\bar\rho$ is constant and finite on $\Sigma'$.
So $\Sigma'$ is a vertical component of $D$ or meets $A$.
The order is at most $0$ in the first case by \cref{lem:orders}(b) and $0$ in the second, a contradiction.

Hence $\operatorname{pr}_1$ is quasi-finite, proper and birational.
By \cref{lem:zmt}, it is an open embedding, and it is an isomorphism because it is proper.
Let $\kappa=\operatorname{pr}_2\circ\operatorname{pr}_1^{-1}\colon S\to V$.
It is the identity on $A$, and $\bar\rho\circ\kappa=\rho$ is constant on no component of $S\setminus A$,
so $\kappa$ is quasi-finite and hence an open embedding by \cref{lem:zmt}.

Let $H$ be a component of $S\setminus A$.
Since $\kappa$ preserves local rings, $\kappa(H)$ is a dense subset of $\bar H\setminus D_\infty$.
By \cref{lem:open-plane}, the curve $H$ is isomorphic to $\A^1$, and $\rho|_H$ is a nonconstant
polynomial.
Hence $H$ is finite over $\A^1$, and $\kappa(H)$ is closed in $\bar H\setminus D_\infty$.
So $\kappa(H)=\bar H\setminus D_\infty$, which gives the image of $\kappa$.

Suppose that a vertical component $T$ meets $\bar H$.
Since $T$ is disjoint from $D_\infty$, it meets the open set $\kappa(S)$.
So $T\cap\kappa(S)$ is a curve in $\kappa(S)\setminus A$ on which $\bar\rho$ is constant.
This contradicts the hypothesis that $\rho$ is constant on no component of $S\setminus A$.
\end{proof}

\begin{proof}[Proof of \cref{prop:plane-function-nonexact}]
The proof computes intersection numbers in the fibers of $\bar\rho$ over $\A^1$.
We regard $S$ as an open subset of $V$ by \cref{lem:embedding}.
Let $\omega$ be a nowhere vanishing regular $2$-form on $S$, and let $K_V$ be its divisor on $V$.
By \cref{lem:chains,lem:orders,lem:embedding}, the vertical components of $D$ all lie in the
chain of $E$.
So there is at most one, and we call it $T$ if it exists.
If $T$ exists, then $E\cdot T=1$.
Over $\A^1$, the complement of $S$ in $V$ is contained in $E\cup T$, and $K_V$ equals $-2E-T$.
Here and below, the terms with $T$ are absent if $T$ does not exist.

Let $c\in\A^1$ and $F=\bar\rho^*(c)$.
Then $E\cdot F=1$, because $\bar\rho|_E$ is an isomorphism.
The affine surface $S$ contains no complete curve.
So every component of $F$ is equal to $T$ or meets $E\cup T$.

Suppose first that $T$ does not exist or is not a component of $F$.
Then every component of $F$ meets $E$.
Since $E\cdot F=1$, the fiber $F$ is reduced and irreducible.
Hence the fiber $F\cap S$ of $\rho$ is also reduced and irreducible.

Now, suppose that $T$ is a component of $F$.
Since $E\cdot T=1=E\cdot F$, the multiplicity of $T$ in $F$ is $1$, and the other components
$\Lambda_1,\dots,\Lambda_k$ of $F$ do not meet $E$.
Every $\Lambda_i$ meets $T$, so
\[
K_V\cdot\Lambda_i=(-2E-T)\cdot\Lambda_i=-T\cdot\Lambda_i\le-1 .
\]
From $F\cdot\Lambda_i=0$ and $T\cdot\Lambda_i>0$, we get $\Lambda_i^2<0$.
The curve $\Lambda_i$ is a smooth rational curve, because it is a component of a fiber of a
$\PP^1$-fibration \cite[Lemma~1.4.2(1)]{GMM}.
So the adjunction formula gives $K_V\cdot\Lambda_i+\Lambda_i^2=-2$.
Hence $\Lambda_i^2=-1$ and $T\cdot\Lambda_i=1$.
Let $\mu_i$ be the multiplicity of $\Lambda_i$ in $F$.
Then $F\cdot\Lambda_i=0$ reads
\[
\mu_i=1+\sum_{j\ne i}\mu_j\,\Lambda_j\cdot\Lambda_i .
\]
If $\Lambda_i$ met $\Lambda_j$ for some $j\ne i$, then $\mu_i>\mu_j$ and
$\mu_j>\mu_i$, which is impossible.
So all $\mu_i$ are $1$, and the fiber $F\cap S$ of $\rho$ is reduced.

Thus all fibers of $\rho$ are reduced, and only the fiber over $\bar\rho(T)$ can be reducible.
\end{proof}

\subsection{The use of exactness}\label{subsec:residues}
For an exact form, the reducible fiber that \cref{prop:plane-function-nonexact} allows does not
occur.

\begin{lemma}\label{lem:separate}
Let $\rho\colon S\to\A^1$ be an $\A^1$-fibration on a smooth affine surface with an exact nowhere
vanishing regular $2$-form $\omega$, and let $v$ be a coordinate of the generic fiber with
$\omega=d\rho\wedge dv$.
Suppose that $c\in\A^1$ is a point such that the fiber $\rho^*(c)$ is reduced and reducible.
Then there are two components $\Gamma_1$, $\Gamma_2$ of $\rho^*(c)$ and an integer $d_{12}\ge2$ with
the following property.
Let $H\subset S$ be an irreducible curve that is finite over $\A^1$, and let $R_H\in\C(\rho)[v]$ be
the monic irreducible polynomial that vanishes on $H$.
Then the orders of $R_H$ along $\Gamma_1$ and $\Gamma_2$ differ by a multiple of $d_{12}$.
\end{lemma}
A coordinate $v$ as in the lemma exists by \cite[Lemma~3.1(c)]{Fib}.
\begin{proof}
The idea is to express the orders of $R_H$ by the pole orders of the differences of fiber
coordinates near the components, and to take for $\Gamma_1$, $\Gamma_2$ a pair with the smallest
pole order.

Let $\Gamma_1,\dots,\Gamma_k$ be the components of $\rho^*(c)$.
By \cite[Lemma~3.2]{Fib}, there are an open neighborhood $N$ of $c$ and functions $w_i$ with the
following property.
Let $S_{\Gamma_i}$ be the complement in $\rho^{-1}(N)$ of the components $\Gamma_j$ with $j\ne i$.
Then $(\rho,w_i)\colon S_{\Gamma_i}\to N\times\A^1$ is an isomorphism, and $\omega=d\rho\wedge dw_i$.
By \cite[Lemma~3.1(c)]{Fib}, $w_i-v\in\C(\rho)$.
Since $\omega$ is exact, $w_i-w_j$ has a pole of order $d_{ij}\ge2$ at $c$ for all $i\ne j$
\cite[Lemma~4.3(b)]{Fib}.
Put $d_{ii}=0$.
Number the components so that $d_{12}$ is the smallest of the numbers $d_{ij}$ with $i\ne j$.
Let $i\ge3$.
If $d_{1i}\ne d_{2i}$, then the pole order of $w_1-w_2=(w_1-w_i)-(w_2-w_i)$ is the larger of
$d_{1i}$ and $d_{2i}$, so the smaller of these numbers is less than $d_{12}$, a contradiction.
Hence $d_{1i}=d_{2i}$.

Let $\zeta$ run through the roots of $R_H$ in the field of Puiseux series in $\rho-c$, so that
$R_H=\prod_\zeta(v-\zeta)$.
Let $\hat H$ be the normalization of $H$.
Since $H$ is finite over $\A^1$, the roots are the expansions of $v|_{\hat H}$ at the points
of $\hat H$ over $c$.
The image in $H$ of each of these points lies on exactly one component $\Gamma_i$, because the components are
disjoint by \cref{lem:fibers-A1}(a).
The function $w_i$ is regular at this image.
So, for every root $\zeta$ given by this point, $\zeta-(v-w_i)$ is a series without negative
exponents, and we say that $\zeta$ \emph{belongs} to $\Gamma_i$.

The curve $\Gamma_j$ is given by $\rho=c$ in $S_{\Gamma_j}\cong N\times\A^1$.
So the order along $\Gamma_j$ of a polynomial in $\C(\rho)[w_j]$ is the smallest order at $c$ of its
coefficients.
This order is a valuation.
It extends to polynomials in $w_j$ over the field of Puiseux series, and the extension is
multiplicative by Gauss's lemma.
If $\zeta$ belongs to $\Gamma_i$, then
\[
v-\zeta=w_j+(w_i-w_j)-\bigl(\zeta-(v-w_i)\bigr),
\]
and the last term has no negative exponents.
So the order of $v-\zeta$ along $\Gamma_j$ is $-d_{ij}$.
Let $s_i$ be the number of roots that belong to $\Gamma_i$.
Then the order of $R_H$ along $\Gamma_j$ is $-\sum_is_id_{ij}$.
Since $d_{1i}=d_{2i}$ for $i\ge3$, the orders along $\Gamma_1$ and $\Gamma_2$ differ by
$d_{12}(s_1-s_2)$ up to sign.
\end{proof}

\begin{proposition}\label{prop:variable}
Let $S$ be a smooth affine surface with an exact nowhere vanishing regular $2$-form, let
$\rho\colon S\to\A^1$ be an $\A^1$-fibration, and let $A$ be an open plane of $S$.
Then $\rho$ is constant on every component of $S\setminus A$, and $\rho|_A$ is a variable.
\end{proposition}
For $S=A=\A^2$, the second assertion follows from the theorem of Abhyankar, Moh and Suzuki
\cite[Theorem~1.3.14]{GMM}, applied to a general fiber of $\rho$.
\begin{proof}
We first reduce to the case where $\rho$ is constant on no component of $S\setminus A$.
Remove from $S$ the components of $S\setminus A$ on which $\rho$ is constant.
The result is a smooth affine surface \cite[Lemma~2.1]{Fib} that contains $A$, and the $2$-form
restricts to an exact nowhere vanishing $2$-form on it.
The restriction of $\rho$ to it is an $\A^1$-fibration, because $\rho|_A$ is a nonconstant polynomial, which
takes every value, and only components of finitely many fibers are removed.
By \cref{lem:open-plane}, the components of $S\setminus A$ are disjoint, so the components of the
complement of $A$ in the new surface are those of $S\setminus A$ on which $\rho$ is not constant.
So we may replace $S$ by the new surface and show that $S=A$.

Let $H_1,\dots,H_q$ be the components of $S\setminus A$.
By \cref{lem:embedding}, every $H_i$ is finite over $\A^1$.
By \cref{prop:plane-function-nonexact}, all fibers of $\rho$ are reduced.
Suppose that a fiber is reducible, and let $\Gamma_1$, $\Gamma_2$ and $d_{12}$ be as in
\cref{lem:separate}.
By \cref{lem:class-group}(b), there are integers $e_i$ and a rational function $g$ on $S$ whose
divisor is $\Gamma_1-\sum_ie_iH_i$.
On the generic fiber, $g$ has the same divisor as $\prod_iR_{H_i}^{-e_i}$.
So their quotient is a unit of $\C(\rho)[v]$, and $g=\varepsilon\prod_iR_{H_i}^{-e_i}$ with
$\varepsilon\in\C(\rho)$.
Since the fiber is reduced, $\varepsilon$ has the same order along $\Gamma_1$ and $\Gamma_2$.
By \cref{lem:separate}, the orders of $g$ along $\Gamma_1$ and $\Gamma_2$ differ by a multiple of
$d_{12}\ge2$.
But these orders are $1$ and $0$, a contradiction.

So all fibers of $\rho$ are reduced and irreducible.
By \cref{lem:planes-if}, applied with $U=S$, there is an isomorphism $S\cong\A^1\times\A^1$ whose first
component is $\rho$.
So the divisor class group of $S$ is zero, and $S=A$ by \cref{lem:class-group}(b).
Hence $\rho|_A$ is a variable.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:planes}}{Theorem 1.1}}\label{subsec:proof-planes}
We describe the open planes by \cref{prop:variable} and count the choices of components in the fibers.

\begin{proof}[Proof of \cref{thm:planes}]
(a) Let $U$ be an open plane of $S$.
By \cref{prop:variable}, applied with $A=U$, every component of $S\setminus U$ is a component of a fiber
of $\rho$, and $\rho|_U$ is a variable.
Let $c\in\A^1$.
Since the components of $\rho^{-1}(c)$ are pairwise disjoint by \cref{lem:fibers-A1}(a), each of them
lies in $U$ or is a component of $S\setminus U$.
The restriction of $\rho^*(c)$ to $U$ is the divisor of $\rho|_U-c$.
It is a prime divisor, because $\rho|_U-c$ is again a variable and hence generates a prime ideal of
$\mathcal O(U)$.
Thus exactly one component of $\rho^*(c)$ lies in $U$, it has multiplicity $1$, and the others lie in
$S\setminus U$.
So $U$ is the union of one component of multiplicity $1$ of $\rho^*(c)$ for every $c\in\A^1$.
The converse is \cref{lem:planes-if}.

(b) This is part of \cref{prop:variable}.

(c) By (a), $\lvert\Pl(S)\rvert$ is the number of choices of one component of multiplicity $1$ of
$\rho^*(c)$ for every $c\in\A^1$, that is, $\prod_{c\in\A^1}r_c(\rho)$.
Different choices give different unions, because the union meets $\rho^{-1}(c)$ in the chosen component.
By \cref{lem:fibers-A1}(b), all but finitely many fibers are reduced and irreducible, and $r_c(\rho)=1$
for them.
\end{proof}
Given (a), part (b) of \cref{thm:planes} also follows from known results.
Let $U\in\Pl(S)$.
By (a), every fiber of $\rho|_U$ is a component of a fiber of $\rho$, so it is isomorphic to $\A^1$.
A polynomial in two variables with rational general fiber and irreducible fibers is a variable
\cite[Lemma~1.7]{MS80}, \cite[Theorem~2]{NN02}.

\begin{remark}\label{rem:plane-function}
The reducible fiber that \cref{prop:plane-function-nonexact} allows can occur, and the hypothesis of
exactness in \cref{prop:variable} and in \cref{thm:planes}(a) and (b) cannot be dropped.
Let $S=\{xy=z(z+1)\}\subset\A^3$ and $\rho=y$.
This is the surface of \cref{lem:xmy} with $m=1$, $f=z(z+1)$, $a_1=0$ and $a_2=-1$.
\Cref{lem:xmy} is proved in \cref{sec:examples} independently of this section.
By \cref{lem:xmy}(a) and (c), the form $x^{-1}dx\wedge dz$ is regular and vanishes nowhere on $S$, and the
complement $A=U_1$ of the line $L_2=\{x=0,\ z=-1\}$ is an open plane with coordinates $x$ and $w_1=z/x$.
The function $\rho$ is a coordinate on the line $L_2=S\setminus A$, so it is constant on no component of
$S\setminus A$.
The fiber of $\rho$ over $0$ is reduced with the two components $\{y=z=0\}$ and $\{y=z+1=0\}$, and the
other fibers of $\rho$ are isomorphic to $\A^1$.
In the coordinates $(x,w_1)$ of $A$, we have $\rho|_A=w_1(xw_1+1)$, because $xy=z(z+1)$ and $z=xw_1$.
This polynomial is reducible, so it is not a variable.
The open plane $A$ contains one component of $\rho^*(0)$ and meets the other.
\end{remark}
\section{Danielewski surfaces}\label{sec:examples}
We prove \cref{thm:xmy} by \cref{thm:planes} for $m\ge2$ and by automorphisms of the surface for $m=1$.

\begin{lemma}\label{lem:xmy}
Let $m\ge1$, let $f\in\C[z]$ have the roots $a_1,\dots,a_d$ with $d\ge2$, all simple, and let
$S\subset\A^3$ be the Danielewski surface $x^my=f(z)$.
For $i=1,\dots,d$, let $L_i$ be the line $\{x=0,\ z=a_i\}$, and let $U_i$ be the complement in $S$ of the
lines $L_l$ with $l\ne i$.
\begin{enumerate}
\item The surface $S$ is smooth, and $\omega=x^{-m}\,dx\wedge dz$ is a nowhere vanishing regular $2$-form on
$S$.
\item If $m\ge2$, then $\omega$ is exact.
\item The function $w_i=(z-a_i)/x^m$ is regular on $U_i$, the morphism $(x,w_i)\colon U_i\to\A^2$ is an
isomorphism, and $\omega=dx\wedge dw_i$ on $U_i$.
\item The function $x\colon S\to\A^1$ is an $\A^1$-fibration.
Its fiber over every $c\ne0$ is reduced and isomorphic to $\A^1$, and $x^*(0)=L_1+\dots+L_d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The open subsets $S\cap\{x\ne0\}$ and $S\cap\{df/dz\ne0\}$ cover $S$, because $x=0$ gives $f(z)=0$, and
the roots of $f$ are simple.
The partial derivatives of $x^my-f(z)$ with respect to $y$ and $z$ are $x^m$ and $-df/dz$.
So $S$ is smooth, with the local coordinates $x$, $z$ on the first subset and $x$, $y$ on the second.
It is irreducible, because $x^my-f(z)$ has degree $1$ in $y$ and its coefficients $x^m$ and $f(z)$ are
coprime.
The differential of the equation of $S$ gives
\begin{equation}\label{eq:dz}
\frac{df}{dz}\,dz=x^{m-1}\,(my\,dx+x\,dy) .
\end{equation}
Hence $\omega=(df/dz)^{-1}\,dx\wedge dy$ on the second subset, and $\omega$ is regular and vanishes nowhere on
both subsets.

(b) By \eqref{eq:dz}, the $1$-form $\theta=x^{1-m}\,dz/(1-m)$, which is regular where $x\ne0$, equals
$(my\,dx+x\,dy)/\bigl((1-m)\,df/dz\bigr)$ where $x\ne0$ and $df/dz\ne0$.
Hence $\theta$ is regular on $S$.
Its differential is $\omega$ on the dense open subset where $x\ne0$, and hence on $S$.

(c) The function $w_i$ is regular where $x\ne0$.
The other points of $U_i$ lie on $L_i$, where the polynomial $f(z)/(z-a_i)$ does not vanish.
Near these points, $w_i$ is the quotient of $y$ by this polynomial, so it is regular.
Since $f(a_i)=0$, the polynomial $f(a_i+x^mw)$ is divisible by $x^m$.
So the morphism
\[
\A^2\to S,\qquad (x,w)\longmapsto\bigl(x,\ x^{-m}f(a_i+x^mw),\ a_i+x^mw\bigr),
\]
is defined, and its image lies in $U_i$, because $z=a_i$ at its points with $x=0$.
It is inverse to $(x,w_i)$ on the dense open subsets where $x\ne0$, so the two morphisms are inverse
isomorphisms.
On $U_i$, we have $dz=x^m\,dw_i+mx^{m-1}w_i\,dx$, so $dx\wedge dz=x^m\,dx\wedge dw_i$, and
$\omega=dx\wedge dw_i$.

(d) The fiber of $x$ over $c\ne0$ is the curve $y=c^{-m}f(z)$ in the plane $x=c$, which is reduced and
isomorphic to $\A^1$.
So $x$ is surjective with general fiber $\A^1$.
The fiber over $0$ is the union of the lines $L_1,\dots,L_d$.
By (c), $x$ is one of the two coordinates of $U_i\cong\A^2$, so it vanishes to order $1$ along $L_i$.
\end{proof}

\begin{proof}[Proof of \cref{thm:xmy}]
(a) Let $m\ge2$.
By \cref{lem:xmy}(a) and (b), the surface $S$ carries an exact nowhere vanishing regular $2$-form.
We apply \cref{thm:planes}(a) to the $\A^1$-fibration $\rho=x$ of \cref{lem:xmy}(d).
So the open planes of $S$ are the complements of all lines $L_l$ but one, that is, the sets
$U_1,\dots,U_d$.

(b) Let $m=1$.
By \cref{lem:xmy}(c), $U_1$ is an open plane.
For $\lambda\in\C$, let
\[
\sigma_\lambda(x,y,z)=\Bigl(x+\frac{f(z+\lambda y)-f(z)}{y},\ y,\ z+\lambda y\Bigr).
\]
The quotient is a polynomial in $y$ and $z$, because the numerator vanishes at $y=0$.
If $(x',y',z')=\sigma_\lambda(x,y,z)$, then $x'y'-f(z')=xy-f(z)$, and $\sigma_{-\lambda}(x',y',z')=(x,y,z)$.
So $\sigma_\lambda$ is an automorphism of $\A^3$ that maps $S$ onto $S$.
Hence $\sigma_\lambda(U_1)$ is an open plane of $S$, and its complement is the union of the curves
$\sigma_\lambda(L_l)$ with $l\ge2$.
Since $f(a_l)=0$, the curve $\sigma_\lambda(L_l)$ consists of the points
$\bigl(f(a_l+\lambda y)/y,\ y,\ a_l+\lambda y\bigr)$ with $y\in\C$.
For $\lambda'\ne\lambda$ and $l,l'\ge2$, the function $z-\lambda y$ is constant on $\sigma_\lambda(L_l)$ but
not on $\sigma_{\lambda'}(L_{l'})$.
So $\sigma_\lambda(U_1)\ne\sigma_{\lambda'}(U_1)$, and $\Pl(S)$ is infinite.

If $\lambda\ne0$ and $l\ge2$, then $x=f(a_l+\lambda y)/y$ on $\sigma_\lambda(L_l)$ is a polynomial of degree
$d-1\ge1$ in $y$.
So the complement of $\sigma_\lambda(U_1)$ is not a union of components of fibers of $x$.
\end{proof}

\begin{lemma}\label{lem:xmy-nonexact}
Let $m=1$ in \cref{lem:xmy}.
Then no nowhere vanishing regular $2$-form on $S$ is exact.
\end{lemma}
This is \cite[Proposition~6\,(1) and~(4)]{DKR}; see also \cite[proof of Proposition~6.2]{EtDan}.
\begin{proof}
By \cref{lem:class-group}(a), applied to the open plane $U_1$, every nowhere vanishing regular $2$-form on $S$
is a constant multiple of $\omega$.
By \cref{lem:xmy}(a), (c) and (d), \cite[Lemma~4.3]{Fib} applies to the fibration $x$ near its fiber over $0$,
with the function $x$ on the neighborhood $\A^1$ of $0$.
Its other data are the components $L_1$, $L_2$ of $x^*(0)$ and the functions $w_1$, $w_2$.
Since $w_2-w_1=(a_1-a_2)x^{-1}$ has a pole of order $1$ at $0$, the form $\omega$ is not exact by
\cite[Lemma~4.3(b)]{Fib}.
\end{proof}
\section{Galois \'etale morphisms from the plane}\label{sec:galois}
We prove \cref{thm:galois} by lifting an $\A^1$-fibration of $S_\varphi$ to a finite \'etale covering that
contains the plane, and then prove the converse.

Let $S$ be a smooth affine surface, let $\varphi\colon\A^2\to S$ be an \'etale morphism, and let $S_\varphi$ be
as in \cref{subsec:results}, so that $S_\varphi\setminus\varphi(\A^2)$ is finite.
The surface $S_\varphi$ is smooth and affine \cite[Lemma~2.1]{Fib}.

\subsection{The covering and the fibration}\label{subsec:covering}
The existence of an $\A^1$-fibration rests on the logarithmic Kodaira dimension.

\begin{lemma}\label{lem:kodaira}
Let $S$ be a smooth affine surface with a dominant morphism from $\A^2$.
Then $S$ has an $\A^1$-fibration onto a smooth curve.
\end{lemma}

\begin{proof}
The logarithmic Kodaira dimension of $\A^2$ is $-\infty$ \cite[Theorem~1.2.3(2)]{GMM}.
It does not increase under a dominant morphism of smooth surfaces \cite[Lemma~1.2.2]{GMM}, applied to
completions with simple normal crossing boundaries that are compatible with the morphism.
So that of $S$ is $-\infty$ as well.
By \cite[Theorem~1.2.3(3)]{GMM}, the surface $S$ has a dominant morphism to a curve with general fiber
$\A^1$.
Since $S$ is normal, this morphism factors through the normalization of the curve.
Its image there is dense and constructible, hence open, so it is a smooth curve.
\end{proof}

The next lemma describes the covering in \cref{thm:galois}(b) and \cref{thm:converse}.
It uses neither a $2$-form nor \cref{thm:galois}.

\begin{lemma}\label{lem:kummer}
Let $S'$ be a smooth affine surface, let $n\ge2$, and let $\rho\colon S'\to\A^1$ be an $\A^1$-fibration whose
fiber over $0$ is $n\Gamma$ for a curve $\Gamma$.
Let $t$ be a root of $T^n-\rho$ in an extension of $\C(S')$, and let $\nu\colon\widetilde S\to S'$ be the
normalization of $S'$ in $\C(S')(t)$.
\begin{enumerate}
\item The polynomial $T^n-\rho$ is irreducible over $\C(S')$, the surface $\widetilde S$ is smooth and affine,
and $\nu$ is a cyclic \'etale covering of degree $n$.
\item The function $t\colon\widetilde S\to\A^1$ is an $\A^1$-fibration whose fiber over $0$ is reduced.
For $\tau\ne0$, the morphism $\nu$ maps the fiber $t^*(\tau)$ isomorphically onto the fiber $\rho^*(\tau^n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The polynomial $T^n-\rho$ is irreducible over $\C(S')$, because it is irreducible over $\C(\rho)$ by
Eisenstein's criterion at $\rho=0$, and $\C(\rho)$ is algebraically closed in the purely transcendental
extension $\C(S')$ of $\C(\rho)$ (\cref{lem:fibers-A1}(b)).
So the extension $\C(S')(t)/\C(S')$ is Galois of degree $n$, with the cyclic group of the $n$-th roots of
unity acting on $t$ by multiplication.
Over the complement of $\Gamma$ in $S'$, the function $\rho$ is a unit, so $\nu$ is \'etale there.
Near a point of $\Gamma$, the function $\rho$ is the product of the $n$-th power of a local equation of
$\Gamma$ and a unit.
So the quotient of $t$ by this local equation is an $n$-th root of the unit.
This shows that $\nu$ is \'etale there and that $t$ vanishes to order $1$ along $\nu^{-1}(\Gamma)$.
Hence $\nu$ is a cyclic \'etale covering of degree $n$, and $\widetilde S$ is smooth.
It is affine, because $\nu$ is finite.

(b) Let $\tau\ne0$.
The fiber product of $S'\setminus\Gamma$ with the \'etale covering $t\mapsto t^n$ of $\A^1\setminus\{0\}$ is
finite and \'etale over $S'\setminus\Gamma$, hence normal, and its function field is $\C(S')(t)$.
So it is the part of $\widetilde S$ over $\A^1\setminus\{0\}$, and $\nu$ maps the fiber $t^*(\tau)$
isomorphically onto the fiber $\rho^*(\tau^n)$.
In particular, $t$ is an $\A^1$-fibration, because its fiber over $0$ is the nonempty set $\nu^{-1}(\Gamma)$.
This fiber is reduced, because $t$ vanishes to order $1$ along $\nu^{-1}(\Gamma)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:galois}]
We prove \textup{(b)}, then \textup{(c)}, and then \textup{(a)}.
Let $\omega=d\theta$ be an exact nowhere vanishing regular $2$-form on $S$.

\emph{Part \textup{(b)}: the covering.}
Let $G$ be the Galois group of $\C(\A^2)/\C(S)$, which has order $n$, and let
$\nu\colon\widetilde S\to S_\varphi$ be the normalization of $S_\varphi$ in $\C(\A^2)$.
Since $\varphi$ is dominant, the units of $S_\varphi$ are constant, as assumed throughout
\cite[p.~157]{M05}.
Since $S_\varphi\setminus\varphi(\A^2)$ is finite, \cite[Lemma~1.2\,(2)]{M05} and its proof, which uses the
purity of the branch locus, apply to $\varphi$.
They show that $\nu$ is finite and \'etale, that $G$ acts freely on $\widetilde S$ with quotient
$S_\varphi$, and that $\varphi=\nu\circ\iota$ for an open embedding $\iota\colon\A^2\to\widetilde S$.
So $\widetilde S$ is smooth and affine, and $\nu$ has degree $n$.
The pull-back $\nu^*\omega=d(\nu^*\theta)$ of the restriction of $\omega$ to $S_\varphi$ is exact and vanishes
nowhere on $\widetilde S$.

\emph{Part \textup{(b)}: the lifted fibration.}
By \cref{lem:kodaira}, $S_\varphi$ has an $\A^1$-fibration $\rho_0\colon S_\varphi\to C$ onto a smooth
curve.
Let $\widetilde C$ be the normalization of $C$ in the algebraic closure of $\C(C)$ in $\C(\widetilde S)$,
and let $\tilde\rho_0\colon\widetilde S\to\widetilde C$ be the induced morphism.
The group $G$ acts on $\widetilde C$, and $\tilde\rho_0$ is equivariant.
By \cref{lem:fibers-A1}(b), $\C(S)$ is purely transcendental over $\C(C)$, so $\C(C)$ is algebraically
closed in $\C(S)$.
Hence the invariants of $G$ in $\C(\widetilde C)$ form the field $\C(C)$, and $\widetilde C/G=C$.
The image of $\tilde\rho_0$ is stable under $G$ and maps onto $C$, so $\tilde\rho_0$ is surjective.
A general fiber of $\tilde\rho_0$ is irreducible, because $\C(\widetilde C)$ is algebraically closed in
$\C(\widetilde S)$.
It is a connected component of the preimage under $\nu$ of a general fiber of $\rho_0$, so it is a connected
finite \'etale covering of $\A^1$, and hence isomorphic to $\A^1$.
So $\tilde\rho_0$ is an $\A^1$-fibration.

The group $G$ acts faithfully on $\widetilde C$.
Indeed, an element of $G$ that acts trivially on $\widetilde C$ maps every general fiber of
$\tilde\rho_0$ to itself.
An automorphism of finite order of $\A^1$ has a fixed point, and $G$ acts freely on $\widetilde S$, so this
element is $1$.
The curve $\widetilde C$ is dominated by $\A^2$ through $\tilde\rho_0\circ\iota$.
So it is rational, and its units are constant because those of $\A^2$ are.
Hence $\widetilde C$ is $\A^1$ or $\PP^1$.

\emph{Part \textup{(b)}: the base is the affine line.}
Suppose that $\widetilde C=\PP^1$.
Then $C=\widetilde C/G$ is $\PP^1$.
The quotient morphism $\widetilde C\to C$ has degree $n\ge2$.
By the Riemann--Hurwitz formula \cite[Chapter~IV, Corollary~2.4]{Hartshorne}, the ramification indices $e_P$
of the points $P$ of $\widetilde C$ satisfy $\sum_P(e_P-1)=2n-2$.
Since the points over one point of $C$ contribute at most $n-1<2n-2$, the morphism has at least two branch
points.
Let $c$ be one of them.
As $G$ permutes the points over $c$ transitively, all have the same ramification index, at least $2$.
So every component of the fiber of $\rho_0\circ\nu$ over $c$ has a multiplicity divisible by this index.
Since $\nu$ is \'etale and surjective, the same holds for the nonempty fiber $\rho_0^*(c)$.
Thus $\rho_0$ has two fibers that are not reduced.
This contradicts \cite[Theorem~1.1(a)]{Fib}, applied to $\rho_0$, because $\omega$ trivializes the canonical
bundle of $S_\varphi$.

\emph{Part \textup{(b)}: the group and the function $t$.}
So $\widetilde C\cong\A^1$, and $G$ is a group of order $n$ of automorphisms of $\widetilde C$.
It fixes the mean of any of its orbits.
In a coordinate $t$ of $\widetilde C$ that vanishes at this point, $G$ acts by multiplying $t$ by the $n$-th
roots of unity, which form the only subgroup of order $n$ of $\C^*$.
We regard $t$ as a function on $\widetilde S$.
Hence the invariant function $t^n$ on $\widetilde C$ descends to an isomorphism $C=\widetilde C/G\to\A^1$.
Its composition with $\rho_0$ is an $\A^1$-fibration $\rho\colon S_\varphi\to\A^1$ with $\rho\circ\nu=t^n$.
Only the identity of $G$ fixes $t$, so $\C(\A^2)=\C(S)(t)$ by Galois theory.
So $\widetilde S$ is the normalization of $S_\varphi$ in $\C(S)(t)$ with $t^n=\rho$, and $\nu$ is a cyclic
\'etale covering of degree $n$.
This proves \textup{(b)} for this $\rho$.

Let $\rho'$ be any $\A^1$-fibration of $S_\varphi$ as in \textup{(a)}, let $t'$ be a root of $T^n-\rho'$, and let
$\nu'\colon\widetilde S'\to S_\varphi$ be the normalization of $S_\varphi$ in $\C(S)(t')$.
By \cref{lem:kummer}(a), applied to $S_\varphi$ and $\rho'$, the polynomial $T^n-\rho'$ is irreducible over
$\C(S)$.
So $\widetilde S'$ is irreducible, and $\nu'$ is a cyclic \'etale covering of degree $n$.
The surface $\widetilde S$ is simply connected, because it contains the dense open plane $\iota(\A^2)$
\cite[Lemma~1.1.12(1)]{GMM}.
The fiber product $\widetilde S\times_{S_\varphi}\widetilde S'$ is finite and \'etale over $\widetilde S$, hence smooth,
so its irreducible components are its connected components.
Let $W$ be one of them.
Its projection to $\widetilde S$ is finite and \'etale, so the complex points of $W$ form a connected finite
covering space of $\widetilde S$, and the projection is an isomorphism.
So $W$ is the graph of a morphism $\psi\colon\widetilde S\to\widetilde S'$ with $\nu'\circ\psi=\nu$.
It is finite and \'etale, because $\nu$ and $\nu'$ are, so it maps $\widetilde S$ onto the irreducible surface
$\widetilde S'$.
It has degree $1$, because $\nu$ and $\nu'$ both have degree $n$, so $\psi$ is an isomorphism.
Hence $\C(S)(t')\cong\C(\A^2)$ over $\C(S)$, we take $t'$ in $\C(\A^2)$, and $\varphi=\nu'\circ\iota'$ with the
open embedding $\iota'=\psi\circ\iota$.
This proves \textup{(b)} for $\rho'$.
The first sentence of \textup{(c)} for $\rho'$ follows as in the first paragraph of Part \textup{(c)} below,
with $\widetilde S'$, $\nu'$, $t'$ and $\iota'$ in place of $\widetilde S$, $\nu$, $t$ and $\iota$.
This uses that $t'$ is an $\A^1$-fibration, by \cref{lem:kummer}(b).
The second sentence of \textup{(c)} does not depend on the fibration.

\emph{Part \textup{(c)}.}
The function $t\colon\widetilde S\to\A^1$ is an $\A^1$-fibration, because $\tilde\rho_0$ is one.
The surface $\widetilde S$ carries the exact nowhere vanishing regular $2$-form $\nu^*\omega$, and
$\iota(\A^2)$ is an open plane of $\widetilde S$.
By \cref{thm:planes}(a), applied to $\widetilde S$ and $t$, the set $\iota(\A^2)$ is the union of one
component $\widetilde\Gamma_\tau$ of $t^{-1}(\tau)$ for every $\tau\in\A^1$, and $\widetilde\Gamma_\tau$ has
multiplicity $1$ in $t^*(\tau)$.

For $\tau\in\A^1$, let $F_\tau$ be the fiber of $\rho$ over $\tau^n$.
Since $\rho\circ\nu=t^n$, the preimage $\nu^{-1}(F_\tau)$ is the union of the curves $t^{-1}(\xi\tau)$ with
$\xi^n=1$.
Hence
\begin{equation}\label{eq:kept}
F_\tau\cap\varphi(\A^2)=F_\tau\cap\nu(\iota(\A^2))=\bigcup_{\xi^n=1}\nu(\widetilde\Gamma_{\xi\tau}) .
\end{equation}
The right side is closed, because $\nu$ is finite.
Its complement in $F_\tau$ is finite, because $S_\varphi\setminus\varphi(\A^2)$ is finite.
Every component of $F_\tau$ is a curve, so $F_\tau$ is equal to the right side of \eqref{eq:kept}.
So $\varphi(\A^2)$ contains every fiber of $\rho$, and $\varphi(\A^2)=S_\varphi$.
This proves \textup{(c)}.

\emph{Part \textup{(a)}.}
Let $\tau\in\A^1$ and $\xi^n=1$.
Since $\nu$ is \'etale and $\rho\circ\nu=t^n$, the multiplicity of $\nu(\widetilde\Gamma_{\xi\tau})$ in
$\rho^*(\tau^n)$ is the order of $t^n-\tau^n$ along $\widetilde\Gamma_{\xi\tau}$, and
$\widetilde\Gamma_{\xi\tau}$ has multiplicity $1$ in $t^*(\xi\tau)$.
So this multiplicity is $n$ if $\tau=0$.
If $\tau\ne0$, it is $1$, because near $t^{-1}(\xi\tau)$ the function $t^n-\tau^n$ is the product of
$t-\xi\tau$ and a unit.
By \eqref{eq:kept}, the fiber $F_0$ is the curve $\Gamma=\nu(\widetilde\Gamma_0)$, which is isomorphic to
$\A^1$ by \cref{lem:fibers-A1}(a), and $\rho^*(0)=n\Gamma$.
For $\tau\ne0$, the fiber $F_\tau$ is the union of the $n$ curves $\nu(\widetilde\Gamma_{\xi\tau})$, so it is
reduced and has at most $n$ components.
This proves \textup{(a)}.
\end{proof}

\begin{remark}\label{rem:H}
If the image of a Galois \'etale morphism $\varphi\colon\A^2\to S$ has a finite complement, as in \cite{M05},
then the normalization of $S$ in $\C(\A^2)$ is a finite \'etale covering that contains the plane as a dense
open subset \cite[Lemma~1.2\,(2)]{M05}.
So this normalization is simply connected \cite[Lemma~1.1.12(1)]{GMM}, and the Galois group of
$\C(\A^2)/\C(S)$ is the fundamental group of $S$.
If $S$ and $\varphi$ also satisfy the hypotheses of \cref{thm:galois}, then $S_\varphi=S$, and this
normalization is the covering $\nu$.
Since $S$ then has the $\A^1$-fibration $\rho$ over $\A^1$, the cyclicity of the group $G$ also follows from
\cite[Lemma~1.4\,(1)]{M05}.
Miyanishi's condition (H) says that, for any two components of $\widetilde S\setminus\iota(\A^2)$ and any two
elements of $G$, the images of the two components under the two elements are equal or disjoint
\cite[p.~165]{M05}.
He states it when $S_\varphi=S$; for $S_\varphi\ne S$ we use the same condition for $\widetilde S\to S_\varphi$.
Under the hypotheses of \cref{thm:galois}, this condition holds automatically.
Indeed, by \cref{thm:galois}(c), the components of $\widetilde S\setminus\iota(\A^2)$ are components of
fibers of $t$.
Since $G$ permutes these fibers, any two images of the components are equal or disjoint by
\cref{lem:fibers-A1}(a).
\end{remark}

\subsection{The converse}\label{subsec:converse}
Every $\A^1$-fibration as in \cref{thm:galois}(a) gives Galois \'etale morphisms from the plane, and no
$2$-form is needed.

\begin{theorem}\label{thm:converse}
Let $S$ be a smooth affine surface, let $S'\subseteq S$ be
the complement of finitely many curves, possibly none, and let $n\ge2$.
Let $\rho\colon S'\to\A^1$ be an $\A^1$-fibration whose fiber over $0$ is $n\Gamma$ for a curve
$\Gamma\cong\A^1$ and whose other fibers are reduced and have at most $n$ components.
Define $t$, $\widetilde S$ and $\nu$ as in \cref{thm:galois}\textup{(b)}, with $S'$ in place of $S_\varphi$.
Then every union $U$ of one component of every fiber of $t$ is an open plane of $\widetilde S$, and $U$ can
be chosen such that $\nu(U)$ meets every component of every fiber of $\rho$.
For every $U$ chosen in this way, the composition $\varphi\colon\A^2\to S$ of an isomorphism $\A^2\cong U$,
the morphism $\nu|_U$ and the inclusion $S'\subseteq S$ is a Galois \'etale morphism of degree $n$ with
$S_\varphi=S'$.
\end{theorem}

The morphisms in \cref{thm:converse} are those of Miyanishi \cite[Lemma~1.13]{M05}, applied to $S'$.
\Cref{thm:converse} adds that every union $U$ is an open plane and that $S_\varphi=S'$.
If $S'=S$ and all fibers of $\rho$ are irreducible, then $S$ is an affine pseudo-plane in the sense of
\cite[Definition~1.5]{M05}, and the construction is also \cite[Lemma~1.9\,(1)]{M05}.

\begin{proof}[Proof of \cref{thm:converse}]
The surface $S'$ is smooth and affine by \cite[Lemma~2.1]{Fib}.

By \cref{lem:kummer}, $\nu$ is a cyclic \'etale covering of degree $n$, so $\C(S)(t)/\C(S)$ is Galois of
degree $n$.
Moreover, $\widetilde S$ is smooth, and $t$ is an $\A^1$-fibration whose fibers are reduced by
\cref{lem:kummer}(b), because the fibers of $\rho$ over the points $c\ne0$ are reduced.

Let $U\subseteq\widetilde S$ be the union of one component of every fiber of $t$.
By \cref{lem:planes-if}, applied to $\widetilde S$ and $t$, the set $U$ is an open plane of $\widetilde S$.
Let $\varphi$ be the composition of an isomorphism $\A^2\cong U$, the morphism $\nu|_U$ and the inclusion
$S'\subseteq S$.
It is \'etale, and its extension of function fields is $\C(S)(t)/\C(S)$, which is Galois of degree $n$.
The morphism $\nu$ is finite, so it maps every component of a fiber of $t$ onto a component of a fiber of
$\rho$.
Since the components of the fibers of $\rho$ are pairwise disjoint (\cref{lem:fibers-A1}(a)), a component of
a fiber of $\rho$ that meets $\nu(U)$ is the image of a component contained in $U$.
For $\tau\ne0$, the $n$ fibers $t^{-1}(\xi\tau)$ with $\xi^n=1$ are mapped isomorphically onto the fiber of
$\rho$ over $\tau^n$ by \cref{lem:kummer}(b), and this fiber has at most $n$ components.
So $U$ can be chosen such that $\nu(U)$ meets all components of all fibers of $\rho$.
If $\nu(U)$ meets all of them, it contains them, so $\varphi(\A^2)=S'$, and $S_\varphi=S'$ as $S\setminus S'$
is a union of curves.
\end{proof}
\section{Questions}\label{sec:questions}
We state three questions on the cases that \cref{thm:planes,thm:galois,thm:converse} leave open.

\begin{question}\label{q:m-one}
Let $f\in\C[z]$ have $d\ge2$ roots, all simple, and let $S$ be the Danielewski surface $xy=f(z)$.
What are the orbits of the automorphism group of $S$ on $\Pl(S)$? Are there finitely many?
\end{question}

The set $\Pl(S)$ is infinite by \cref{thm:xmy}(b).
If $d\ge3$, there are at least two orbits, because the two open embeddings of \cite[Proposition~13.3]{BGV}
do not differ by automorphisms of the plane and of the surface.

\begin{question}\label{q:no-fibration}
Let $S$ be a smooth affine surface with an exact nowhere vanishing regular $2$-form and an open plane, and
suppose that $S$ has no $\A^1$-fibration onto $\A^1$.
Is $\Pl(S)$ finite?
\end{question}

By \cref{lem:kodaira}, a surface as in \cref{q:no-fibration} has an $\A^1$-fibration onto a smooth curve.
The curve is rational, because the open plane dominates it, and its units pull back to units of $S$, which are
constant by \cref{lem:class-group}(a).
So it is $\A^1$ or $\PP^1$, and by the hypothesis it is $\PP^1$.
Exactly one fiber of this fibration is reducible or not reduced, and its complement is an open plane
\cite[Theorem~1.3]{Fib}.

\begin{question}\label{q:not-galois}
Let $S$ be a smooth affine surface with an exact nowhere vanishing regular $2$-form.
What are the \'etale morphisms $\A^2\to S$ that are not Galois?
\end{question}

Let $m\ge2$, let $f\in\C[z]$ have $d\ge2$ roots, all simple, and let $S$ be the Danielewski surface $x^my=f(z)$.
Surjective \'etale morphisms from the plane onto $S$ are constructed in \cite[Theorem~1.1(b)]{EtDan}.
They are not Galois \cite[Proposition~6.4]{EtDan}, and in particular they are not isomorphisms.

\end{document}